\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Worst-Case Energy Growth in Linearized Pipe Flow Proven to Scale as the Reynolds Number Squared},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Energy growth in pipe flow]{Worst-Case Energy Growth in Linearized Pipe Flow Proven to Scale as the Reynolds Number Squared}
\author{Dave Goel}

\newcommand{\RR}{\mathbb R}
\newcommand{\DD}{\mathbb D}

\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathcal L}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\art}{\mathrm{a}}
\newcommand{\cor}{\mathrm{b}}
\newcommand{\mA}{\mathsf A}

\newcommand{\grad}{\nabla}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Dop}{\mathcal D}
\newcommand{\Hs}{\mathcal H}
\newcommand{\lp}{\lesssim}

\newcommand{\zax}{e_z}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25673498}{December 27, 2026, 02:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LWDDW.XSPQS}{mathpreprints.org/LWDDW.XSPQS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We study small disturbances of laminar flow in a circular pipe with no-slip walls, driven by a fixed pressure gradient (Hagen--Poiseuille flow), at high Reynolds number $R$.
For the linearized equations we prove that the supremum of the kinetic energy gain over all times and all initial disturbances is of order $R^2$: it lies between $cR^2$ and $CR^2$ with absolute constants $c,C>0$.
The $L^2$ norm of the velocity disturbance is amplified at most by the factor $CR\exp(-ct/R)$ at time $t$.
The largest velocity response to a time-harmonic force, that is, the supremum of the resolvent norm on the imaginary axis, is of order $R^2$ as well.
These bounds hold with the same constants on the infinite pipe and on all periodic pipes whose axial period is at least one pipe radius. The upper bounds are uniform in all wave numbers, and the lower bounds concern the suprema over all disturbances and forces.
The proof subtracts the transported Stokes flow and estimates the two factors of energy production separately, using a cancellation in the wall corrector.
For waves of length comparable to $R$ or longer it passes to a singular limit and takes computer-assisted results of Chandler as an input.
For the nonlinear Navier--Stokes equations, real divergence-free initial disturbances that vanish on the wall and have $H^1$ norm at most $cR^{-4}$ give unique global strong solutions, and the flow returns exponentially to the laminar profile, again uniformly in the length of the pipe.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/LWDDW.XSPQS}{mathpreprints.org/LWDDW.XSPQS} and \href{https://github.com/david44hello/paper_pipe_flow_energy_growth/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 02:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25673498}{doi:10.5281/zenodo.25673498} (latest \href{https://doi.org/10.5281/zenodo.25673497}{25673497}) \textperiodcentered{} \href{https://github.com/david44hello/paper_pipe_flow_energy_growth/tree/v1}{GitHub v1}
\item \textbf{2026-12-27, 10:05 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25682286}{doi:10.5281/zenodo.25682286} (latest \href{https://doi.org/10.5281/zenodo.25673497}{25673497}) \textperiodcentered{} \href{https://github.com/david44hello/paper_pipe_flow_energy_growth/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_pipe_flow_energy_growth/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
The kinetic energy of a disturbance in a pipe can grow substantially
even when all linear modes decay. How large can the amplification become
when one optimizes over the initial disturbance, time and spatial
frequencies? And how large is the velocity response to a
time-harmonic force? For the linearized equations at high Reynolds
number $R$ we show that both suprema, of the kinetic energy gain and of the
resolvent norm on the imaginary axis, are of order $R^2$, with constants
that do not depend on the length of the pipe (Theorem~\ref{linear}).
These are bounds for different operator norms: the energy gain is the square of a
ratio of two velocity norms, and the harmonic response is a ratio of
velocity to force. For the nonlinear equations we give a sufficient
radius, of order $R^{-4}$ in $H^1$, within which every real divergence-free
disturbance that vanishes on the wall decays exponentially
(Theorem~\ref{nonlinear}).

Let $\DD$ be the unit disk, $x\in\DD$, $r=|x|$, and
$\Omega=\DD\times Z$ where $Z=\RR$ or $Z=\RR/(b\mathbb Z)$ with
$b\ge1$. Use the unnormalized volume measure and the usual inhomogeneous
Sobolev norms. In units of the pipe radius and centreline speed,
$\nu=R^{-1}$ is viscosity. The profile $V(r)\zax$, $V=1-r^2$, has
constant pressure gradient $-4\nu\zax$. We keep the imposed gradient
fixed, so perturbation pressure is periodic in the periodic problem.
No extra constraint is imposed on the flux of the axial mean.
Set $W(u)=x\cdot u_\perp=r u_r$, with $u_\perp$ the two transverse
components. The perturbation equations with no slip are
\begin{equation}\label{ns}
 u_t-\nu\Delta u+V\partial_z u-2W(u)\zax+\grad p
 =-u\cdot\grad u,\qquad \Div u=0,\qquad u|_{r=1}=0 .
\end{equation}
Let $\Hs$ be the orthogonal complement in complex $L^2(\Omega)^3$ of
gradients of $H^1$ potentials, $\PP$ the orthogonal projection
onto $\Hs$ and $\mA=-\PP\Delta$ the positive Stokes operator. Write
\[
 \LL_\nu u=-\nu\mA u-\PP(V\partial_z u-2W(u)\zax),\qquad
 D(\LL_\nu)=D(\mA)=H^2\cap H^1_0\cap\Hs,\qquad
 S_\nu(t)=\exp(t\LL_\nu).
\]
The space $\Hs$ expresses zero normal trace and incompressibility.
Write $\norm{\cdot}_2$ for the norm of $L^2(\Omega)$,
$\norm{\cdot}_{\Hs\to\Hs}$ for the operator norm on $\Hs$ and $L^2_t$ for
square integrability over $t\in(0,\infty)$.

\begin{theorem}\label{linear}
There are absolute constants $c,C,\nu_*>0$, independent of $\nu$ and of the
length of the pipe, such that, on the infinite pipe
$\Omega=\DD\times\RR$ and on every periodic pipe
$\Omega=\DD\times\RR/(b\mathbb Z)$ with $b\ge1$, for $0<\nu\le\nu_*$,
\begin{align}
 \norm{S_\nu(t)}_{\Hs\to\Hs}&\le C\nu^{-1}\ee^{-c\nu t}\qquad (t\ge0),
 \label{semigroup}\\
 c\nu^{-2}\ \le\ \sup_{t\ge0}\norm{S_\nu(t)}_{\Hs\to\Hs}^2
 &\le C\nu^{-2},\label{energygain}\\
 c\nu^{-2}\ \le\ \norm{(-\LL_\nu)^{-1}}_{\Hs\to\Hs}
 &\le \sup_{\tau\in\RR}\norm{(\ii\tau-\LL_\nu)^{-1}}_{\Hs\to\Hs}
 \le C\nu^{-2}.\label{resgain}
\end{align}
\end{theorem}
The supremum in \eqref{energygain} is that of the kinetic energy gain
$\norm{S_\nu(t)u}_2^2/\norm{u}_2^2$, and it is the same for real
disturbances (Section~\ref{sharpness}). The supremum in \eqref{resgain}
is that of the ratio of the $L^2$ norms of the velocity and force
amplitudes for forces with the time dependence $\exp(\ii\tau t)$.

\begin{theorem}\label{nonlinear}
There are absolute constants $\epsilon,c,C,\nu_*>0$ such that for the same
pipes and $0<\nu\le\nu_*$, real data $u_{\rm in}\in H^1_0\cap\Hs$
with $\norm{u_{\rm in}}_{H^1}\le\epsilon\nu^4$ give a unique global
strong solution of \eqref{ns}, continuous in $H^1_0\cap\Hs$
and locally square integrable in $H^2$. The pressure is determined
up to functions of time. The velocity satisfies
\begin{equation}\label{nonlin-decay}
 \sup_{t\ge0}\ee^{c\nu t}\bigl(\nu\norm{u(t)}_2+
     \nu^{5/3}\norm{u(t)}_{H^1}\bigr)
 +\nu^{13/6}\norm{\ee^{c\nu t}u}_{L^2_t H^2}
 \le C\norm{u_{\rm in}}_{H^1}.
\end{equation}
\end{theorem}

\subsection*{Prior work and scope}
Schmid and Henningson \cite{SH} identified the importance of axially
independent rolls of angular order one in numerical optimization of
energy growth. Meseguer and Trefethen \cite[(34), (38), Table~3]{MT}
reported linear scaling in $R$ for peak velocity gain and quadratic
scaling for the zero-frequency resolvent in that mode.
\AA s\'en and Kreiss \cite[Theorems~3.1 and 4.2]{AK} proved resolvent
estimates in a region of the spectral plane and a quadratic bound for
selected wave numbers, including the predicted maximizing mode.
They also explain \cite[p.~452]{AK} how, by earlier work of Kreiss,
Lundbladh and Henningson \cite{KLH}, a resolvent bound in the whole
unstable half-plane leads to a sufficient condition for nonlinear
stability. Our proof of Theorem~\ref{nonlinear} uses instead estimates
of the two factors of energy production.
Theorem~\ref{linear} gives upper bounds uniform in all wave numbers
and matching lower bounds for the unrestricted suprema. We do not
claim attainment, a common growth law for individual modes, or sharp
numerical constants.

Chen, Wei and Zhang \cite{CWZ} proved high-Reynolds-number spectral
stability for fixed periods and developed the coupled radial equations
and wall corrections used here. We cite that paper by the numbers of its
arXiv version. In an earlier paper \cite[Theorems~1.1--1.3]{Goel} we
obtained quantitative semigroup and nonlinear estimates at fixed
period, including a sufficient $H^1$ radius of order $\nu^{45/8}$.
Sections~\ref{short} and~\ref{wall} below use its local forcing formulas,
its spectral margin and its frequency estimates, and the last section
adapts its pressure argument.
Open Question~6.3 there asks how the threshold depends on the period
and what holds in the infinite pipe. Theorem~\ref{nonlinear} gives a
sufficient radius that is uniform in the length and covers the
infinite pipe. The norms are not divided by the length, so this radius
limits the disturbance as a whole. The dependence of the optimal exponent on the length
remains open. A separate question is how much the radial
velocity alone grows at a prescribed time and a fixed nonzero axial
frequency. For this \cite{GoelA} gives a lower bound of order
$\nu^{-1/3}$ at times of order $\nu^{-1/3}$. We do not use that result here.
Chandler \cite[Theorem~1.1]{Ch} proved linear exponential decay for
every Reynolds number with constants uniform in the period but with
unspecified Reynolds dependence. We use that theorem and, separately,
its underlying finite tests. Section~\ref{face} details the passage to
a parameter face outside the physical finite-$R$ problem. We take
the cited computer-assisted inequalities as inputs and did not repeat
their verification.
For any single fixed period, once $\nu$ is small enough depending on
that period, the nonzero frequencies need only the short-wave analysis
below, and the zero mode is triangular.

At fixed finite period, the sharp growth restricted to nonzero axial
frequencies is not determined here. On the infinite pipe, removing the single
frequency zero leaves the $L^2$ operator norm unchanged. We use bands
of small positive frequencies for the lower bound there. The nonlinear
radius in Theorem~\ref{nonlinear} is sufficient and we do not claim
optimality. In particular, it does not decide the question posed by
Ma \cite{Ma} about disturbances of size $o(\nu)$ in $H^2$, which
may be much larger.

We include transport in an energy-contractive Stokes comparison problem.
Its defect before Leray projection is purely axial. The reduced source
terms contain at most one radial derivative, multiplied by the axial
frequency. A further gain comes from estimating the axial velocity
after the common part of two wall profiles cancels.

\section{Reduction to the factors of energy production}\label{reduction}

We use standard Stokes theory on the disk and the pipe, as in
\cite[\S\S2 and 8]{Ch}. For clarity, the bound
\begin{equation}\label{stokes}
 \norm{v}_{H^2}\le C\norm{\mA v}_2
\end{equation}
is uniform in the length. The transverse Poincar\'e inequality gives
the $H^1$ bound. For the remaining derivatives, on a slab of length four
subtract the slab mean of the Stokes pressure. The bounded right inverse
of divergence on the slab controls that pressure in $L^2$ by the local
$L^2$ norm of $\mA v$ and $H^1$ norm of $v$. Multiply by an axial
cutoff supported away from the ends and equal to one on the middle
unit slab. The forcing of the cutoff Stokes problem is bounded in
$L^2$ by the same norms, its divergence in $H^1$ by the velocity
$H^1$ norm, and the divergence has zero integral. Apply smooth-domain
Dirichlet Stokes regularity on the slab with ends rounded outside the
support, as in \cite[\S8]{Ch}. Summing squares proves \eqref{stokes}.
For a periodic pipe use the periodic lift and cover a period by unit
slabs with bounded overlap, also for their enlargements since $b\ge1$.
In particular $\norm{\mA^{1/2}v}_2=\norm{\grad v}_2$ on the form domain.
The lower order terms are relatively bounded with relative bound zero.

Use the axial Fourier transform and angular Fourier series in
cylindrical components, with Parseval normalization. In a mode
$\exp(\ii n\theta+\ii\ell z)$ write
$\grad_\ell=(\grad_x,\ii\ell)$ and $\Delta_\ell=\Delta_x-\ell^2$
on Cartesian components. Conjugation and reflection let us assume
$n,\ell\ge0$. The radial norm uses $r\dd r$ on $(0,1)$, omitting
common angular factors. Each fiber uses the projection orthogonal to
$\grad_\ell H^1(\DD)$, and has compact-resolvent Stokes operator.
The decomposition follows from the orthogonal form decomposition,
or \cite[\S8]{Ch}. In particular it applies on the line. There the
fiber at zero does not contribute to the direct integral.

Fix a small absolute $\gamma>0$ chosen below. In the linear forced
equation put $u=\ee^{\gamma\nu t}u_{\rm phys}$ and
$g=\ee^{\gamma\nu t}g_{\rm phys}$, so
\begin{equation}\label{forced}
 u_t=(\LL_\nu+\gamma\nu)u+\PP g,\qquad u(0)=u_{\rm in}.
\end{equation}
Begin with smooth time-compact forcing. Write $\norm{\cdot}_{t,2}$
for the norm in $L^2(0,\infty;L^2)$, either on a mode or on the
whole pipe, and $X=\norm{u_{\rm in}}_2+\nu^{-1/2}\norm g_{t,2}$
in the corresponding space. We will prove
\begin{equation}\label{L2goal}
 \sup_t\norm{u(t)}_2+\sqrt\nu\norm{\grad u}_{t,2}
 +\norm{W(u)}_{t,2}\le C\nu^{-1}X .
\end{equation}
Indeed in each mode, with the inner product linear in the first argument,
\begin{equation}\label{energy}
 \tfrac12\partial_t\norm u_2^2+\nu\norm{\grad_\ell u}_2^2
 =\gamma\nu\norm u_2^2+2\re\ip{W(u)}{u_z}+\re\ip g u .
\end{equation}
The shift and the last term are controlled using transverse Poincar\'e
and Young's inequality. Thus it suffices to bound
\begin{equation}\label{product}
 \norm{W(u)}_{t,2}\le C\nu^{-1}X,\qquad
 \norm{W(u)}_{t,2}\norm{u_z}_{t,2}\le C\nu^{-2}X^2 .
\end{equation}
Indeed with $\gamma$ smaller than one quarter of the transverse
Dirichlet eigenvalue, integration of \eqref{energy} gives
\[
 \sup_t\norm u_2^2+\nu\norm{\grad_\ell u}_{t,2}^2
 \lp X^2+\norm{W(u)}_{t,2}\norm{u_z}_{t,2}.
\]
We use the product before summing over modes. The energy inequality
already gives \eqref{L2goal} directly if
$\nu((n-1)_+^2+\ell^2)\ge4$, since the circular Cartesian polarizations
have orders $n\pm1$ and the axial component has order $n$.
In the rest of the proof we may therefore restrict to
\begin{equation}\label{box}
 n,\ell\le3\nu^{-1/2}.
\end{equation}
The exact mean $\ell=0$ consists of transverse Stokes flow and a
Dirichlet heat equation forced by $2W(u)$ and the axial forcing.
Testing each successively yields $\norm{u_\perp}_{t,2}\lp\nu^{-1/2}X$
and $\norm{u_z}_{t,2}\lp\nu^{-3/2}X$, as required.

For $\ell>0$ and a large fixed constant $K$ we treat $\ell\ge K\nu$
in Sections~\ref{short}--\ref{wall} and $0<\ell\le K\nu$ in
Sections~\ref{face}--\ref{long}. All inequalities hold also for
smaller nonnegative choices of $\gamma$. The constants in the
quantitative bounds are absolute once $K$ is fixed. Auxiliary
fixed-mode decay prefactors, local continuation neighborhoods,
frequency bandwidths used for lower bounds and coefficients in
the uniqueness argument need not be uniform.

\section{Transport subtraction and radial inputs}\label{short}

Assume \eqref{box} and $\ell\ge K\nu$. Put $q=\ell/\nu$, so
$q\ge K$ and $\ell^3\le 9q$. Let $p$ in this section denote a
\emph{velocity}, the solution of \eqref{forced} with $2W\zax$ deleted,
using exactly the same initial value and forcing.
The projected transport is skew on the fiber, and hence
\begin{equation}\label{pbound}
 \sup_t\norm{p(t)}_2+\sqrt\nu\norm{\grad_\ell p}_{t,2}\lp X .
\end{equation}
Then $v=u-p$ solves the full linear equation from zero data with
unprojected forcing $f=2W(p)\zax$. We claim
\begin{equation}\label{target}
 \norm{W(v)}_{t,2}\lp\nu^{-1}d X,\qquad
 \norm{v_z}_{t,2}\lp\nu^{-1}d^{-1} X,\qquad
 d=\min(\sqrt\ell,1).
\end{equation}
This suffices for \eqref{product} since $d\ge\sqrt\nu$ and
\eqref{pbound} gives both inequalities for $p$.

The time Fourier transform of the zero extension of $v$ solves
$(s-\LL_\nu)\widehat v=\PP\widehat f$ at
$s=-\gamma\nu+\ii\tau$. To justify this before obtaining a uniform
bound, regard a single mode as periodic with period $2\pi/\ell$.
Lemma~3.1 and (B.8) of \cite{Goel} give a spectral margin
$2\mu$ with $\mu=c_*\sqrt{\nu\ell/(2\pi)}$. Indeed their smallness
requirements have the form
\[
 \nu\le C_1\min(\ell,1),\qquad
 \nu\ell\le C_2,\qquad \nu\le C_3\ell
\]
for positive absolute constants. These hold by choosing $K$ large
and $\nu_*$ small in \eqref{box}. We take $\gamma\nu\le\mu$.
On each fixed mode, analyticity and the spectral margin give
exponential decay of the weighted $u$ after the support of $g$.
The transverse Poincar\'e inequality gives the same conclusion
for $p$ by the comparison energy estimate. Thus $v=u-p$ belongs to
$L^2$ in time although $2W(p)$ need not have compact time support.
The zero initial value of $v$ removes the boundary term in the time
transform. No period-dependent norm constant from this argument is
used below.

Suppress time Fourier hats. Use the radial operators
\[
 \widehat\Delta=\partial_r^2+r^{-1}\partial_r-n^2/r^2-\ell^2,\quad
 \lambda=1+s/(\ii\ell),\qquad
 \ell\im\lambda=\gamma\nu .
\]
For $n\ge1$ put
\[
 N=n^2+r^2\ell^2,\quad a=2r\ell^2/N,\quad
 \Dop=\widehat\Delta-a\partial_r,\quad
 W=W(v),\quad W_1=\Dop W,\quad U=x\cdot(\Delta_\ell v)_\perp .
\]
We use the reduction of \cite[\S2]{CWZ} with the local inhomogeneous
formulas of \cite[Proposition~2.3]{Goel}. In our special case
\begin{equation}\label{coupled}
 \begin{aligned}
 -\nu(2\widehat\Delta U-\Dop^*W_1)+\ii\ell(\lambda-r^2)U&=F_1,\\
 -\nu\Dop U+\ii\ell(\lambda-r^2)W_1+4\ii n^2\ell W/N&=F_2,\\
 F_1=-\ii\ell r f_z',\qquad F_2&=F_1-2\ii\ell n^2 f_z/N .
 \end{aligned}
\end{equation}
The formal adjoint uses measure $r\dd r$. At $r=1$ we have
$W=W'=0$ and $U=W_1$. The axial recovery identity is
\begin{equation}\label{recovery}
 2\ii\ell v_z=U-\widehat\Delta W=U-W_1-a W'.
\end{equation}
For $n=0$ let $D=\partial_r^2+r^{-1}\partial_r-r^{-2}-\ell^2$.
Then $\Omega_1=Dv_r$ satisfies
\begin{equation}\label{scalar}
 -\nu D\Omega_1+\ii\ell(\lambda-r^2)\Omega_1
 =G=-\ii\ell f_z',\qquad v_r(1)=v_r'(1)=0 .
\end{equation}
All solutions have the regular behavior at zero. Write $S(\tau)$ for
the radial $L^2$ norm of $(F_1,F_2)$ or $G$, respectively. The special
forcing has removed one derivative, giving
\begin{equation}\label{source}
 \norm{S}_{L^2_\tau}\lp \ell\norm{W(p)}_{L^2_t H^1(\DD)}
 \lp \ell\nu^{-1/2}X .
\end{equation}
The reductions can first be used for smooth axial forcing on the disk.
Smooth forcing is dense in $H^1$, and the estimates just in terms of
this norm pass to the limit by continuity of the velocity resolvent
at each fixed frequency. This avoids a trace assumption on $f_z'$.

\subsection{Angular order zero}
We give details because loss at small $\ell$ would affect the result.
Use the decomposition of \cite[Appendix B, proof of Proposition~3.4]{Goel}
for \eqref{scalar}. Write
$\Omega_1=\Omega^{\art}+\beta\Omega^{\cor}$, where the artificial
solution has $\Omega^{\art}(1)=0$, and the homogeneous solution has
$\Omega^{\cor}(1)=1$. The associated radial velocities $R^j$ solve
$DR^j=\Omega^j$ with $R^j(1)=0$. Thus
$\beta=-(R^{\art})'(1)/(R^{\cor})'(1)$.
We use \cite[Propositions~7.1--7.2]{CWZ} as stated with the parameter
clarifications of \cite[Proposition B.2 and Remark B.3]{Goel}.
For clarity, the split in \cite[Remark B.3(b)]{Goel} applies here and
in Section~\ref{wall}. It covers all spectral parameters used here. The
case split printed in the arXiv version of \cite[\S\S5.3 and 7]{CWZ} omits
part of the regime near $\lambda=1$, where the critical radius approaches
the wall.
For angular order $n$ put $j=\max(1,n)$ and
$B_j^2=j^2+\ell^2+q|\lambda-1|$. Split at $B_j=C_0q^{1/3}$ for a
sufficiently large absolute $C_0$. On the upper branch the
frozen-coefficient condition follows from
$\ell\im\lambda=\gamma\nu\le\nu(j^2+\ell^2)/3$, taking
$\gamma\le1/3$. On the lower branch let
\[
 L=(2q)^{1/3},\qquad d_A=(\lambda-1)/2-\ii(j^2+\ell^2)/(2q).
\]
Then $|Ld_A|\le 2^{-2/3}C_0^2$,
$\im(Ld_A)\le0$ and $j+\ell\le\sqrt2\,C_0q^{1/3}$.
This is the Airy regime. For the principal wall derivative see
\cite[(5.17) and the calculation after (7.11)]{CWZ}.
The split by $B_j$ covers all cases even when $\lambda$
is very close to one.

In particular, (B.7), (B.10)--(B.11) in \cite{Goel} and the two estimates for the
corrector immediately following (B.11) give
\begin{align}
 \norm{\Omega^{\art}}_2 &\lp \nu^{-1}q^{-1/2} S,\qquad
 |(R^{\art})'(1)|\lp \nu^{-1}q^{-5/6}S,\label{axart}\\
 \frac{\norm{\Omega^{\cor}}_2}{|(R^{\cor})'(1)|}
 &\lp (q|\lambda|)^{1/4}+q^{1/3}+1+\sqrt\ell .
 \label{axwall}
\end{align}
Here and below we use those estimates before replacing inverse powers
of $\ell$ by period-dependent constants. For $|\lambda|\le2$, the
right side of \eqref{axwall} is $O(q^{1/3})$. For $|\lambda|>2$,
$\im\lambda=\gamma/q$ and $\re\lambda-r^2$ has constant sign and
modulus at least $c|\lambda|$ on the disk. The imaginary part of the
Dirichlet equation tested with $\Omega^{\art}$ gives
$\norm{\Omega^{\art}}_2\lp S/(\nu q|\lambda|)$.
The same bound applies to $|(R^{\art})'(1)|$ by pairing with the
regular solution of $DJ=0$, $J(1)=1$, which satisfies $0\le J\le r$.
Thus in both cases $\norm{\Omega_1}_2\lp \nu^{-1}q^{-1/2}S$.
By the Dirichlet energy identity for $D$ and divergence,
\[
 \norm{v_r}_2\le(1+\ell^2)^{-1}\norm{\Omega_1}_2,\qquad
 \norm{v_z}_2\le\ell^{-1}(1+\ell^2)^{-1/2}\norm{\Omega_1}_2 .
\]
Since $\nu^{-1}q^{-1/2}\ell\nu^{-1/2}=\nu^{-1}\sqrt\ell$,
Plancherel and \eqref{source} give \eqref{target}.
Any uncoupled swirl in the comparison solution was already controlled
in \eqref{pbound}.

\section{Nonzero angular orders and the common wall profile}\label{wall}

Fix $n\ge1$ and put
\[
 m=n+\ell,\qquad Z_*= (nq)^{1/2}+(q^2|\lambda|)^{1/3},\qquad
 A=(q|\lambda-1|)^{1/2}+q^{1/3}+m .
\]
We list the needed inputs of \cite[Propositions~4.2, 5.1, 5.2 and 6.1,
Lemma~6.1]{CWZ} using \cite[Appendices A--B]{Goel}, including
Remark B.3 for the complex spectral parameter and, in its part (b), the
split by $B_j$ described in Section~\ref{short}. In particular the
smallness conditions hold by $\ell\im\lambda=\gamma\nu$ and
$\nu/\min(\ell,1)$ small. We do not invoke uniformity in the period
of the final estimate of either paper.

Existence for the auxiliary problems is as in
\cite[Theorem A.3 and Proposition A.4]{Goel}.
The artificial solution of \eqref{coupled} has $W=W_1=U=0$ at
the wall. The wall solution of the homogeneous system has $W=0$
and $W_1=U=1$ there. Denote the corresponding triples by superscripts
$\art,\cor$. The physical triple is their sum with coefficient
$\beta=-(W^{\art})'(1)/(W^{\cor})'(1)$ on the wall solution.
By \cite[(B.2), (B.3), (B.5)]{Goel},
\begin{equation}\label{base}
 \norm{(W_1^{\art},U^{\art})}_2\lp\frac{S}{\nu Z_*},
 \qquad
 |\beta|\lp \frac{A m^{5/4} S}{\nu n q^{1/4} Z_*^{3/4}} .
\end{equation}
Here (B.2) contributes $\nu Z_*$ and the wall derivative estimate
uses $\ell^{-1/4}(\nu Z_*)^{-3/4}=\nu^{-1}q^{-1/4}Z_*^{-3/4}$.

Following \cite[(6.2)--(6.3)]{CWZ}, split
\[
 (W^{\cor},W_1^{\cor},U^{\cor})=(W_a,U_a,U_a)+(W_e,W_{1,e},U_e),
\]
where $(-\nu\Dop+\ii\ell(\lambda-r^2))U_a=0$,
$\Dop W_a=U_a$, $U_a(1)=1$, $W_a(1)=0$.
The error triple satisfies the artificial system with forcing
\[
 \bigl(\nu(2\widehat\Delta-\Dop^*-\Dop)U_a,
                 -4\ii n^2\ell W_a/N\bigr).
\]
Lemma~6.1 of \cite{CWZ} and the first estimate in its proof give
the following bounds, also using $m\asymp\sqrt{n^2+\ell^2}$:
\begin{align}
 S_e &\lp \nu\ell^2 n^2m^{-4}A^{-1/2}
                 +n^2\ell m^{-5/2}A^{-2},\label{errorforce}\\
 \int_0^\rho |U_a|^2 r\dd r &\lp A^{-1}\exp(-c(1-\rho)A),
                 \qquad 0<\rho\le1 .\label{local}
\end{align}
Here $S_e$ denotes the radial norm of this pair of forces.

\begin{lemma}\label{err}
The combined artificial part satisfies
\[
 \norm{(W_1^{\art},U^{\art})+\beta(W_{1,e},U_e)}_2
 \lp S/(\nu Z_*).
\]
\end{lemma}
\begin{proof}
It suffices by \eqref{base} to check $|\beta|S_e\lp S$.
The first contribution from \eqref{errorforce}, divided by $S$ for
$S>0$, is bounded up to an absolute factor by
\[
 \ell^2n m^{-11/4} A^{1/2} q^{-1/4} Z_*^{-3/4}.
\]
Use $A^{1/2}\lp(q|\lambda|)^{1/4}+q^{1/4}+\sqrt m$.
The first two terms cost at most
$C\ell^{1/4}(q^{-1/2}+q^{-3/8})$ since $Z_*\ge(q^2|\lambda|)^{1/3}$
and $Z_*\ge\sqrt q$. The last costs at most
$C\ell^{3/4}q^{-5/8}$. All are bounded because $\ell^3\le9q$.
The second contribution is bounded by
\[
 Cn m^{-5/4} q^{3/4} A^{-1}Z_*^{-3/4}.
\]
For $|\lambda|\ge1/2$ use $A\ge q^{1/3}$, $Z_*\gtrsim q^{2/3}$.
Otherwise $A\gtrsim\sqrt q$ and $Z_*\ge\sqrt q$.
This proves the estimate, with $S=0$ immediate.
\end{proof}

\begin{lemma}\label{walldecay}
The common profile obeys
\begin{equation}\label{profile}
 m\norm{W_a}_2+\norm{W_a'}_2\lp A^{-3/2},\qquad
 \norm{aW_a'}_2\lp \min(1,\ell^2/n^2) A^{-3/2}.
\end{equation}
\end{lemma}
\begin{proof}
For a regular $w$ vanishing at the wall write
$E_m(w)^2=\norm{w'}_2^2+n^2\norm{w/r}_2^2+\ell^2\norm w_2^2$.
Integration by parts gives
\[
 -\re\ip{\Dop w}w
 = E_m(w)^2-\int_0^1\frac{2\ell^2n^2}{N^2}|w|^2r\dd r
 \ge\tfrac12 E_m(w)^2 ,
\]
since $2r^2\ell^2 n^2/N^2\le1/2$. The one-sided Hardy inequality
on $[1/2,1]$ and the ordinary $L^2$ bound on its complement give
$\norm{w/(1-r)}_2\lp E_m(w)$. By integrating \eqref{local} against
$2(1-\rho)\dd\rho$ we get $\norm{(1-r)U_a}_2\lp A^{-3/2}$.
Testing $\Dop W_a=U_a$ with $W_a$ now gives the first assertion.
For $\ell\le n$ use $a\le2\ell^2/n^2$. For $\ell>n$ use $a\le4$
on $r\ge1/2$. Take a cutoff $\chi$ equal to one up to $1/2$ and zero
past $3/4$. Then
\[
 \Dop(\chi W_a)=\chi U_a+2\chi' W_a'
                +(\chi''+(r^{-1}-a)\chi')W_a
\]
has norm $O(A^{-3/2})$ by \eqref{local} and the first assertion.
Coercivity and $\norm w_2\lp m^{-1}E_m(w)$ give
$E_m(\chi W_a)\lp m^{-1}A^{-3/2}$. On the inner half use
$a\le\ell/n\le m$. This proves \eqref{profile}.
\end{proof}

\begin{proof}[Proof of \eqref{target} for $n\ge1$]
For the combined artificial part, Lemma~\ref{err} and \eqref{source}
give a time-frequency $L^2$ bound on $(W_1,U)$ of
$C\nu^{-1}\sqrt{\ell/n}\,X$. Coercivity gives
$\norm W_2\lp m^{-2}\norm{W_1}_2$ and
$\norm{aW'}_2\lp(\ell/n)m^{-1}\norm{W_1}_2$.
Thus \eqref{recovery} bounds the contribution to $v_z$ by
$C\ell^{-1}\norm{(W_1,U)}_2$. These two estimates give
\eqref{target} for this part.

For the remaining triple $\beta(W_a,U_a,U_a)$, the term $U-W_1$
vanishes identically in \eqref{recovery}. Thus \eqref{profile} controls
the two outputs by $C|\beta|A^{-3/2}$ times, respectively,
\[
 m^{-1},\qquad \ell^{-1}\min(1,\ell^2/n^2).
\]
Since $A\ge q^{1/3}$ and $Z_*\ge q^{1/2}$, \eqref{base} and
\eqref{source} give
\begin{align*}
 \norm{\beta A^{-3/2}}_{L^2_\tau}
 &\lp \frac{m^{5/4}}{\nu n}q^{-1/4-1/6-3/8}
             \ell\nu^{-1/2}X
 =\nu^{-1}\sqrt\ell\,\frac{m^{5/4}}{n}q^{-7/24}X .
\end{align*}
For $n\ge\ell$ the two dimensionless factors after multiplication
are bounded by $C\sqrt\ell\,n^{-3/4}$ and
$C\ell^{3/2}n^{-7/4}$, respectively. They suffice for \eqref{target}.
For $n<\ell$ they are both bounded by $C\ell^{3/4}q^{-7/24}$
which is $O(1)$ because $\ell^3\le9q$. Here $d=1$.
Plancherel completes the proof.
\end{proof}

\section{Exclusion for the limiting disk problem}\label{face}

The remaining range has $\ell=\nu\kappa$ with $\kappa$ bounded.
The axial component in velocity units can be much larger than the
transverse one. In the next section we rescale it by $\nu$. We first
establish the required kernel statement for the resulting limit.

\begin{lemma}\label{limit}
Let $\kappa\ge0$, $\sigma\in\ii\RR$ and
$H_0=\sigma+\ii\kappa V-\Delta_x$. Suppose a transverse vector $a$
and scalar $w$ in $H^1_0(\DD)$ solve
\begin{equation}\label{pencil}
 H_0 a+\grad_x\pi=0,\quad H_0w-2W=d_0,\quad
 \Div_x a=-\ii\kappa w,\quad \int_\DD w=0,\qquad W=x\cdot a,
\end{equation}
with $\pi\in L^2(\DD)$ and spatial constant $d_0$. Then $a=w=0$.
\end{lemma}

The proof uses \cite[Computations 3.1, 6.1--6.2 and 7.1--7.3]{Ch}.
We specify how the domains of these inputs enter. In Chandler's
notation $L=\ell^2$ and $\kappa=\ell R$. For $\kappa>0$ the face
$L=0$ cannot be reached at finite $R$. In particular pointwise
spectral stability for finite $R$ does not give Lemma~\ref{limit}.
We use the parameter ranges in the companion declarations
\cite[\texttt{lean/Pipeflow/Main.lean}, hypotheses
\texttt{hsign}, \texttt{hboxes}, \texttt{hstart}, \texttt{hderiv},
\texttt{hwall}]{Ch}. The coverage and large-product contour tests
there have $\ell>0$. The separation test on the closed boxes
allows $\ell=0$. The declarations record assumptions on the finite
tests, whose verification is given separately in \cite{Ch}.

\subsection{Reduction at the limiting parameters}
Standard disk elliptic and Stokes regularity gives smoothness up to the
boundary by alternating the scalar and the prescribed-divergence
Stokes equations. At $\kappa=0$ test with $a$ and then $w$ and take
real parts. For $\kappa>0$ put $\sigma=-\ii\kappa c$ with $c\in\RR$.
Work in one angular mode. If $W=0$, testing with $w$ and then $a$
again gives zero, so take $W\ne0$. Write
$D_j=\partial_r^2+r^{-1}\partial_r-j^2/r^2$.

For $n=0$ put $R_0=a_r$, $Q=D_1R_0$. Since
$R_0'+R_0/r=-\ii\kappa w$, we have $Q=-\ii\kappa w'$ and
$R_0(1)=R_0'(1)=0$. Differentiating the scalar equation gives
\[
 D_1 Q=\ii\kappa(V-c)Q,\qquad \int_0^1 Qr^2\dd r=0.
\]
Indeed $2W'-\ii\kappa V'w=0$, and the integral follows by testing
$D_1R_0$ against $r$. The regular $Q$ is nonzero by the wall data.
In $X=r^2$, its equation is
$4(XQ_X)_X-Q/X=\ii\kappa(1-X-c)Q$. The moment contradicts
the comparison in \cite[\S3]{Ch} with $J(X)=\sqrt X$ and $L=0$.
More precisely, the interior estimate (3.3) there bounds the initial
part of $\int_0^1 QJ\dd X$, and Computation~3.1 bounds the final
part strictly above that bound in modulus. Its parameter
$b_1=\ell y$ may be zero. The scalar comparison uses $\kappa>0$,
$\ell\ge0$, $\ell^3\le\kappa$ and the regular nonzero branches,
as also recorded in \texttt{ZeroExclusion.lean}, theorem
\texttt{zeroNonzero}. Here the comparison integral is twice the
vanishing radial moment.

For $n\ge1$ the constant $d_0$ drops out. Put
$\Omega_1=D_n W$, $Y=2\ii\kappa w$. Taking divergence gives
$D_n\pi=4\ii\kappa W$ and contraction gives
$\ii\kappa(V-c)W+r\pi'=\Omega_1+Y$.
Apply $D_n$, using
$D_n(r\pi')=r(D_n\pi)'+2D_n\pi$, to get
\begin{equation}\label{limit-eqs}
 \begin{aligned}
 \ii\kappa(V-c)\Omega_1&=D_n(\Omega_1+Y)-4\ii\kappa W,\\
 \ii\kappa(V-c)Y&=D_nY+4\ii\kappa W .
 \end{aligned}
\end{equation}
At the wall $W=W'=Y=0$ by divergence and no slip.
These equations coincide with (2.4)--(2.5) of \cite{Ch} at $L=0$.

For later comparison recall the six-state system (5.1) of \cite{Ch}
at independent $\ell\ge0,\kappa>0,c\in\RR$. With
$\theta=2X\partial_X$, $N=n^2+\ell^2X$, $\alpha=2\ell^2X/N$,
$\rho=n^2/N$, $\beta=2\alpha\rho$, $m_c=\ii\kappa X(1-c-X)$,
$M=N+m_c$, $b_c=4\ii\kappa X\rho$, it reads
\begin{equation}\label{six}
 \begin{aligned}
 \theta^2Y&=MY-\alpha\theta Y+\beta\Omega_1-b_cW,\\
 \theta^2\Omega_1&=(M-\beta)\Omega_1-m_cY+2\alpha\theta Y+
                    \alpha\theta\Omega_1+2b_cW,\\
 \theta^2 W&=NW+\alpha\theta W+X\Omega_1 .
 \end{aligned}
\end{equation}
(In \cite[\S7]{Ch} the letter $\rho$ has another meaning.)
At $\ell=0$ this is precisely \eqref{limit-eqs} together with
$D_n W=\Omega_1$. Set $v=(Y,\Omega_1,W)$ and $\mathbf q=(v,\theta v)$.
The Euler matrix of $\theta\mathbf q$ at zero is
$A_0=\left(\begin{smallmatrix}0&I\\n^2I&0\end{smallmatrix}\right)$,
with eigenvalues $\pm n$. The residue for ordinary $X$ differentiation
is $A_0/2$. The regular solutions have the form
\begin{equation}\label{germ}
 \mathbf q=X^{n/2}\big((v_0,nv_0)+O(X)\big)
\end{equation}
with analytic factor. Indeed, after removal of $X^{n/2}$, the
recurrence divisors $(n+2j)I-A_0$, $j\ge1$, are invertible with
inverse $O_n(1/j)$. The other matrix coefficients are analytic and
uniformly bounded on a fixed small complex disk for small $\ell$ and
fixed $(n,\kappa,c)$. A convergent majorant follows by choosing a
radius where the sum of the norms of their positive-order Taylor terms
times $\sup_{j\ge1}\norm{((n+2j)I-A_0)^{-1}}$ is less than one.
The germ therefore depends continuously on $\ell$.

Smoothness of the original angular functions gives the leading limits
in \eqref{germ}. To identify the resulting solution with the analytic
germ, subtract it, divide by $X^{n/2}$, and project to the two
eigenspaces. The difference satisfies integral equations from zero
with bounded coefficients and kernels $1$ and $(s/X)^n$ for $0<s<X$,
as in \cite[\S5]{Ch}. On a small interval this is a contraction.
In particular $v_0\ne0$ for a nonzero candidate. The state continues
analytically to the open right half-plane since the only possible
poles are at zero and, for $\ell>0$, at $-n^2/\ell^2$. A nonzero
solution has nonzero full state at each regular point.

\subsection{Bounded products and the closed face of the boxes}
Return to $\ell=0$. Normalize
\[
 \int_0^1 \left(\frac{r|W'|^2}{n^2}+\frac{|W|^2}{r}\right)\dd r=1 .
\]
Let $b_1=\norm{\Omega_1}_2/n$, $u_1=\norm Y_2$, $j_n$ the first
positive zero of $J_n$, and $d_c=\operatorname{dist}(c,[0,1])$.
We need the following specialization of \cite[(4.1)--(4.4)]{Ch}:
\begin{align}
 b_1\ge j_n\ge n,\quad nb_1^2\le\kappa+u_1b_1,\quad
 j_n^2u_1&<4\kappa,\label{bounds}\\
 -2/n^2-u_1b_1/(n\kappa)\le c&\le1+u_1b_1/(n\kappa),
 \qquad \kappa d_c u_1\le4\kappa .\label{speed}
\end{align}
Indeed $1=-\ip{\Omega_1}W/n^2\le b_1\norm W_2/n$ and
$j_n\norm W_2\le n$. Pair the first equation of \eqref{limit-eqs}
with $W/n^2$ and write
$P=-2\int_0^1r^2W'\overline W\dd r/n^2$.
The real part gives $b_1^2=\kappa\im P-\re\ip Y{\Omega_1}/n^2$
and $n|P|\le1$ by Cauchy--Schwarz. The imaginary part gives
\[
 c=\int_0^1\left(V\frac{r|W'|^2}{n^2}+
        \left(V-\frac{2r^2}{n^2}\right)\frac{|W|^2}r\right)\dd r
          +\frac{\im\ip Y{\Omega_1}}{n^2\kappa}.
\]
Finally testing the second equation with $Y$ gives
$j_n^2u_1\le4\kappa\norm W_2<4\kappa$ in the real part,
since $\norm W_2^2<\int |W|^2\dd r/r\le1$.
The imaginary part for $c$ outside $[0,1]$ gives the distance estimate.

For $\kappa\le0.011$, \eqref{bounds} gives $n\le5\kappa$, impossible.
For $n\ge34$ and $\kappa\le n^3/4$ it gives $u_1\le n$ and
$1\le1/4+1/n$, also impossible. Thus for $\kappa\le10000$ it
suffices to consider $1\le n\le34$.

Computation~6.1 of \cite{Ch} covers admissible parameter triples
$(\kappa,\ell^2,c)$ in this range by a finite collection of closed
boxes at order $n$. To see that the coverage applies at our limit,
use the precise scalar premises of \texttt{hboxes}
in \cite[\texttt{Main.lean}, lines 138--148]{Ch}. Keep
$\kappa,c,b_1,u_1$ fixed and take $\ell>0$ small. Set
$A_\ell=4\kappa+4\ell^2b_1/n$. Then
\[
 81\ell<\kappa,\quad \ell^3\le\kappa,\quad
 \ell(\ell^2+\max(5.78,(n-1)^2))\le\kappa .
\]
We have $(j_n^2+\ell^2)u_1\le A_\ell$ by the strict inequality in
\eqref{bounds}, and $n^2j_n^2\le(n^2+\ell^2)b_1^2$.
The other premises are \eqref{bounds}--\eqref{speed} with the same
or weaker requirements, including
$\kappa d_c u_1\le A_\ell+(\ell/n)\sqrt{A_\ell u_1}$.
Coverage only requires these scalar witnesses. No solution of the
boundary problem at the nearby parameters is assumed.
The finite union is closed, so it contains $(\kappa,0,c)$.
Computation~6.2 separates the regular and wall planes throughout
each closed box, including $\ell=0$ where present
\cite[\S14, consequences of the finite tests]{Ch}.
The continuation of \eqref{germ} would yield a nonzero common trace
at $X=1/2+3\ii/16$. This excludes the bounded range.

\subsection{Large products and a strict limiting sign}
Assume $\kappa\ge10000$. We have $n^3<4\kappa$ by the preceding
order bound. If $|c|>3$ then $u_1\le2$ and
$b_1\le1+\sqrt{1+\kappa}$, contradicting \eqref{speed}. Thus for
all sufficiently small $\ell>0$,
\[
 k=\sqrt{n^2+\ell^2}<1.89\kappa^{1/3},\qquad |c|\le3 .
\]
These are precisely the large-product bounds (4.5) in \cite{Ch}.
We recall the sign tests of \cite[\S7]{Ch} in the form needed here.
They concern the two Hermitian forms $Q_1,Q_2$ of
\cite[(7.1)--(7.4)]{Ch}, evaluated on solutions
of \eqref{six} along the path
\[
 X=t(1+\ii\eta)\quad(0<t\le t_0),\qquad
 X=1-y(1-0.36\ii),\quad y=1-t,\quad t_0\le t\le1 .
\]
Take $(t_0,\eta,\tau_0)=(1/2,0.36,1.65)$ for $k^2\ge3$,
and $(3/8,0.6,0.55)$ otherwise, where $\tau_0$ is the parameter
called $\tau$ in the first form of \cite[\S7]{Ch}. The match is at $1-y_e$, where
$y_e$ is the largest $y\le1-t_0$ with
$y\sqrt{\kappa(y+|c|)}\le128$. Put $m_0^2=n^2+\ell^2t$,
$f=\min(1,m_0^2/49)$, $v_*=\max(\sqrt\kappa\,t,\sqrt{\kappa t|1-c|})$.
For $n\le6$ entry is the first $t_*$ with $m_0=7$ or $v_*=28$.
The match meets the auxiliary restrictions of Computation~7.3.
Indeed $\lambda_e=y_e\sqrt{\kappa(y_e+|c|)}$ is either $128$
or at least $100(1-t_0)^{3/2}$, hence exceeds $35$ and exceeds
$49$ for the smaller join. Also
$ky_e<1.89\lambda_e^{2/3}<49$ by $\kappa y_e^3\le\lambda_e^2$.
The cited tests, applied for $\ell>0$, give the following.
\begin{enumerate}
\item For $n\le6$, $Q_1$ on nonzero regular states is positive
at entry (Computation~7.1).
\item $Q_1$ increases along nonzero solutions from entry to the
join, or throughout the first segment for $n\ge7$.
It agrees at the join with $Q_2$, which increases from the join
to the match when that segment has positive length
(Computation~7.2 and the join identity).
\item $Q_2$ is negative on nonzero traces from the wall plane
at the match (Computation~7.3).
\end{enumerate}
For fixed $n,\kappa,c$
the join and match are unchanged for small $\ell$, and for $n\le6$
entry is then given by $v_*=28$ independently of $\ell$, strictly
before the join. The forms converge pointwise to their values at
$\ell=0$. Indeed no integer $n$ has $n^2=3$, the correction at
$k\ge100$ stays included for $n=100$, and $f=1$ throughout at $n=7$.
In particular the piecewise formulas use the same branches from the
right at these endpoints. In the second form the parameters
$n^2/k^2$, $1-y(1-n^2/k^2)$ and $N/k^2$ all tend to one.

Take two continuations of the alleged limiting solution to positive
$\ell$. For the first keep the regular leading triple $v_0$ fixed.
For the second keep the full state at the wall fixed. Each tends to
the limiting solution at every fixed nonzero path point by the
uniform recurrence above and continuous dependence of ordinary
differential equations. The two need not be equal for $\ell>0$.
The first two tests imply that at $\ell=0$ the regular first form
is nonnegative and nondecreasing on the active interval. For $n\ge7$
its initial limit at $t=0$ is zero by \eqref{germ}. These are weak
inequalities, so a further argument is needed.

We give the calculation recovering strictness. In the first form
of \cite[(7.1)--(7.2)]{Ch}, at $\ell=0$ one has
$m_0=n$, $f=\min(1,n^2/49)$ and $N=n^2$. The form is real
analytic on $0<t<t_0$, since $\re(M/X)>0$ and the square root of
$M$ continues there with positive real part. As $X\to0$ along the path,
$m_c/M$, $b_c/M$ and $X/M$ are $O(X)$ and $\sqrt M\to n$.
Consequently the fast entries $(f_0,f_1,f_2,f_3)$ of that source
divided by $X^{n/2}$ tend to $(2Y_0,2\Omega_{1,0},0,0)$, where
$v_0=(Y_0,\Omega_{1,0},W_0)$. Indeed the fast sums and differences
have leading terms $Y\pm\theta Y/n$ and
$\Omega_1\pm\theta\Omega_1/n$.
The slow pair has leading terms $\sqrt\kappa(W,\theta W/n)$.
Its Hermitian matrix has both diagonal entries $-0.75f$ and
off-diagonal real part $1.3$. Hence
\begin{equation}\label{strict}
 \lim_{t\downarrow0}\frac{Q_1(t)}{|X|^n}
 =\frac{100}{64n^2}\bigl(64|Y_0|^2+4|\Omega_{1,0}|^2\bigr)
   +\kappa(2.6-1.5f)|W_0|^2>0 .
\end{equation}
If $Q_1$ vanished at the join, it would vanish on the entire active
interval by the weak inequalities, hence throughout the first segment
by real analyticity. This contradicts \eqref{strict}.
The join value is therefore positive. Passing to the limit in the
second-segment inequality for the regular continuation gives a
positive value at the match, including the case of a match at the
join. The wall continuation gives a nonpositive limiting value by
the third test, at the very same state. This contradiction completes
the proof of Lemma~\ref{limit}.
\hfill$\square$

\section{Long waves and the kinetic upper bound}\label{long}

\begin{proposition}\label{low}
For every fixed $0<K<\infty$ there are $\delta>0$, $\nu_K>0$ and
$C_K$ such that for $0<\nu\le\nu_K$, $0<\ell\le K\nu$,
$|\re s|\le\delta\nu$, the velocity resolvent exists and
\begin{equation}\label{lowres}
 (1+|s|/\nu)\bigl(\norm{u_\perp}_2+\nu\norm{u_z}_2\bigr)
 \le C_K\bigl(\nu^{-1}\norm{g_\perp}_2+\norm{g_z}_2\bigr)
\end{equation}
when $(s-\LL_\nu)u=\PP g$. This holds on the disk before angular
decomposition.
\end{proposition}
\begin{proof}
Put $\ell=\nu\kappa$, $s=\nu\sigma$, $a=u_\perp$, $w=\nu u_z$,
$F=(g_\perp/\nu,g_z)$ and $H=\sigma+\ii\kappa V-\Delta_x+\ell^2$.
Writing the physical pressure as $\nu\pi$ we get
\begin{equation}\label{scaled}
 H a+\grad_x\pi=F_\perp,\qquad
 H w-2x\cdot a+\ii\nu^2\kappa\pi=F_z,\qquad
 \Div_x a=-\ii\kappa w .
\end{equation}
Both velocities vanish at the wall. Since $\kappa>0$, $w$ has mean
zero. We keep this constraint in the limit even if $\kappa\to0$.

Take a bounded right inverse $\mathcal B:L^2_0(\DD)\to H^1_0(\DD)^2$
of divergence, where the subscript zero on $L^2$ denotes zero mean.
Choose $M$ large depending on $K$ and $\norm{\mathcal B}$, and then
$\nu_K$ so small that $M\nu_K^2\le1$. Test \eqref{scaled} with
\[
 \left(a+\ii\kappa(1-M\nu^2)\mathcal B w,\ M w\right).
\]
The first entry has divergence $-\ii\kappa M\nu^2 w$, so pressure
cancels including its constant part.
Rotate the identity by $\exp(-\ii\,\mathrm{sign}(\im\sigma)\pi/4)$
with either sign at zero, and take real parts. For $|\re\sigma|\le1$
the coefficient of the diagonal mass is bounded below by
$(|\sigma|-2)/\sqrt2$. Write $D_0^2=\norm a_2^2+M\norm w_2^2$,
$D_1^2=\norm{\grad_x a}_2^2+M\norm{\grad_x w}_2^2$.
The mass cross term is bounded by
$K\norm{\mathcal B}|\sigma|\norm a_2\norm w_2
\le |\sigma|D_0^2/4$ for $M$ large, and the diffusion cross term by
$D_1^2/4+C_K D_0^2$. The transport, lift and bounded
$\ell^2$ terms cost at most $C_K D_0^2$. It follows that
\begin{equation}\label{compact-est}
 |\sigma|D_0^2+D_1^2\le C_K\left(D_0^2+\norm F_2 D_0\right).
\end{equation}
In particular \eqref{lowres} holds at large $|\sigma|$.

If the estimate failed near the imaginary axis for bounded
$|\sigma|$, there would be a sequence with $\nu\to0$,
$\re\sigma\to0$, $D_0=1$ and $\norm F_2\to0$. Pass to a subsequence
with convergent $\kappa,\sigma$ and strong $L^2$ convergence of the
velocities by \eqref{compact-est}. Testing the transverse equation
against $\mathcal B$ of an arbitrary mean-zero scalar bounds the
pressure fluctuation in $L^2$. Pass weakly in $H^1_0$ for velocity
and $L^2$ for that fluctuation. Use only scalar tests of zero mean
in the axial equation. This removes the possibly unbounded mean
pressure and leaves precisely a constant $d_0$ in the limit.
We obtain a nonzero solution of \eqref{pencil}, impossible by
Lemma~\ref{limit}. This proves the asserted estimate in some fixed
strip. At each fixed $\nu,\ell$ the fiber is a bounded perturbation
of the disk Stokes generator with compact resolvent, so injectivity
gives surjectivity by Fredholm theory.
\end{proof}

For these modes Chandler's strict stability at each fixed Reynolds
number \cite[Theorem~1.1]{Ch} excludes any spectrum to the right of
the strip. Hence for $\gamma\le\delta/2$ the weighted solution from
compactly supported forcing is in $L^2$ in time on each fiber.
Extend by zero to $t<0$ and apply the Fourier transform. Its equation
at $s=-\gamma\nu+\ii\tau$ has right side
$\PP\widehat g+(2\pi)^{-1/2}u_{\rm in}$ in the unitary convention.
The initial value term follows either from the distributional
derivative or from the semigroup Laplace transform.
The $L^2_\tau$ norm of $(1+|\tau|/\nu)^{-1}$ is $\sqrt{2\nu}$.
Thus \eqref{lowres} gives
\[
 \norm{u_\perp}_{t,2}+\nu\norm{u_z}_{t,2}
 \lp_K \nu^{-1/2}\norm{u_{\rm in}}_2+\nu^{-1}\norm g_{t,2}
 =\nu^{-1/2}X .
\]
This proves \eqref{product} also in the long-wave range.

Choose $K$ once for Sections~\ref{short}--\ref{wall}, and decrease
$\gamma,\nu_*$ to meet the remaining restrictions. Integrating
\eqref{energy}, then summing the squared estimates in the angular
orders and integrating or summing in $\ell$ proves \eqref{L2goal}.
In doing this one bounds the supremum of the sum by the sum of
the modal suprema. Approximation extends the estimate to all
$u_{\rm in}\in\Hs$ and $g\in L^2_tL^2$. In particular \eqref{semigroup}
holds with $c=\gamma$. Integration of the semigroup proves the
resolvent upper bound in \eqref{resgain}, even for every $\re s\ge0$.

\section{Sharpness on periodic and infinite pipes}\label{sharpness}
Choose a smooth compactly supported, divergence-free horizontal field
$b_0$ of angular order one on the disk with $x\cdot b_0\ne0$, for
example $b_0=\nabla^\perp(\chi(r)\exp(\ii\theta))$ with a nonzero
smooth annular bump $\chi$. Force the steady equation with
$g=(-\Delta_x b_0,0)$. On the mean fiber the solution is
\begin{equation}\label{lower}
 u_\perp=b_0/\nu,\qquad
 u_z=2(-\Delta_{\DD,\mathrm D})^{-1}(x\cdot b_0)/\nu^2 ,
\end{equation}
where the scalar inverse has Dirichlet data. This yields a lower
bound $c\nu^{-2}$ independent of the period, since the common
normalization cancels.

On the infinite pipe one must use a band of positive measure.
At fixed $\nu$, restrict the steady velocity-pressure system to
angular order one. It is a continuous family of bounded maps
\[
 (H^2\cap H^1_0)^3\times H^1\ \longrightarrow\
 (L^2)^3\times H^1
\]
on the disk in that order, including the prescribed divergence
as last output. At $\ell=0$ there is no pressure constant in this
order and the divergence datum has integral zero automatically.
The transverse Dirichlet Stokes solver followed by the scalar
Dirichlet inverse gives an isomorphism. Continuity of the inverse
therefore gives at least half the norm ratio from \eqref{lower}
throughout some positive interval of $\ell$, possibly depending
on $\nu$. The chosen force stays solenoidal at every $\ell$.
Multiplying by an $L^2$ frequency envelope in this interval and
using Plancherel proves the lower bound in \eqref{resgain}.

Finally, the integral of $S_\nu(t)$ over $t>A/\nu$ has norm at most
$C\exp(-cA)\nu^{-2}$ by \eqref{semigroup}. Choose $A$ fixed so
this is less than half the lower bound for $(-\LL_\nu)^{-1}$.
The integral up to $A/\nu$ then has norm at least $c'\nu^{-2}$,
forcing a velocity gain at least $c''\nu^{-1}$. The norm of the real
evolution equals the norm of its complexification by the sum of squares
for real and imaginary parts. This proves Theorem~\ref{linear}.

\section{Nonlinear stability with a length-independent radius}

We first adapt the Stokes-pressure argument of \cite[Lemma~4.2 and
Proposition~4.3]{Goel}. The pressure itself need not have a
period-independent $L^2$ bound. We split off its disk mean.

\begin{lemma}\label{stokespress}
For $v\in D(\mA)$ one has
\begin{equation}\label{adv}
 |\re\ip{V\partial_z v}{\mA v}|
 \le C\bigl(\norm{\grad v}_2^2+
       \norm{\grad v}_2^{3/2}\norm{\mA v}_2^{1/2}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Integration against $-\Delta v$ costs $C\norm{\grad v}_2^2$
since the undifferentiated transport cancels in real part and
$V$ vanishes at the wall. For the pressure part work on a single
axial Fourier fiber, writing $\mA v=-\Delta_\ell v+\grad_\ell p$
and $p=p'+\bar p$, where the bar here denotes the disk average.
Let $\Delta_\ell\phi=p'$ with homogeneous Neumann boundary condition
and zero disk average. Disk Neumann regularity gives
\[
 \norm{\grad_\ell\phi}_{H^1(\DD)}\lp\norm{p'}_{L^2(\DD)}
\]
uniformly in $\ell$. Indeed the positive Neumann eigenvalues are
separated from zero, and both $|\ell|\sqrt\lambda/(\lambda+\ell^2)$
and $\lambda/(\lambda+\ell^2)$ are bounded. Orthogonality and
Green's identity yield
\[
 -\norm{p'}_{L^2(\DD)}^2
 =\ip{\grad_\ell p}{\grad_\ell\phi}
 =\ip{\Delta_\ell v}{\grad_\ell\phi}
 =\ip{\partial_n v}{\grad_\ell\phi}_{\partial\DD}.
\]
For the last equality, $v$ has zero trace and the interior term
against $\grad_\ell\Delta_\ell\phi$ vanishes by incompressibility.
These identities also follow by smooth approximation. For $\ell\ne0$
the axial components of both $v$ and $\mA v$ have zero disk
integral by the solenoidal normal condition. Integration of the
axial Stokes equation then gives
$\ii\ell|\DD|\bar p=\int_{\partial\DD}\partial_n v_z$.
Thus in all cases
\[
 \norm{p'}_{L^2(\DD)}+|\ell\bar p|
 \lp \norm{\partial_n v}_{L^2(\partial\DD)} .
\]
Pair $V\ii\ell v$ against $\grad_\ell p'$ by parts, using
$\Div_\ell(V\ii\ell v)=-2\ii\ell W(v)$. For the constant part
use $|\ell|\norm{v_z}_2|\ell\bar p|$ up to a disk constant.
Summing the pairings costs at most
$C\norm{\grad v}_2\norm{\partial_n v}_{L^2(\partial\Omega)}$.
The disk multiplicative trace inequality, integrated in $z$, and
\eqref{stokes} prove \eqref{adv}.
\end{proof}

Let $Y=\norm{u_{\rm in}}_{H^1}+\nu^{-1/2}\norm g_{t,2}$
for \eqref{forced}. Testing the weighted equation against $\mA u$
and using Lemma~\ref{stokespress} yields, after absorption,
\[
 \partial_t\norm{\grad u}_2^2+\nu\norm{\mA u}_2^2
 \lp \nu^{-1/3}\norm{\grad u}_2^2
        +\nu^{-1}\big(\norm{W(u)}_2^2+\norm g_2^2\big).
\]
The power $-1/3$ comes from Young's inequality with exponents
$4$ and $4/3$. The integrated right side is
$O((\nu^{-1/3}\nu^{-3}+\nu^{-1}\nu^{-2}+1)Y^2)$ by \eqref{L2goal}.
Consequently
\begin{equation}\label{level}
 \sup_{t\ge0}\norm{u(t)}_{H^1}+\sqrt\nu\norm u_{L^2_tH^2}
 \lp \nu^{-5/3}Y .
\end{equation}
The test is justified first on strong linear solutions on finite
intervals. These follow from the self-adjoint Stokes equation with
$L^2$ forcing, since the lower order terms are controlled by the
energy space on each finite interval. Approximation in $H^1_0\cap\Hs$
and $L^2_t L^2$ gives \eqref{level} and continuity in $H^1$.

\begin{proof}[Proof of Theorem~\ref{nonlinear}]
On $C_b([0,\infty);H^1_0\cap\Hs)\cap L^2_tH^2$ take the norm
\[
 \norm u_{\mathcal X}=
 \nu\sup_t\norm{u(t)}_2+\nu^{3/2}\norm u_{L^2_tH^1}
 +\nu^{5/3}\sup_t\norm{u(t)}_{H^1}
 +\nu^{13/6}\norm u_{L^2_tH^2}.
\]
The solution of \eqref{forced} has norm at most $CY$ by
\eqref{L2goal} and \eqref{level}. The three-dimensional Agmon
inequality $\norm u_\infty\lp\norm u_{H^1}^{1/2}\norm u_{H^2}^{1/2}$
has a uniform constant by applying the ordinary inequality on
unit slabs of the lift. Hence
\begin{align*}
 \norm{\ee^{-\gamma\nu t} u\cdot\grad v}_{t,2}
 &\lp \norm u_{L^2_tH^1}^{1/2}\norm u_{L^2_tH^2}^{1/2}
                  \sup_t\norm{v(t)}_{H^1}\\
 &\lp \nu^{-7/2}\norm u_{\mathcal X}\norm v_{\mathcal X}.
\end{align*}
After the linear solve with zero initial data this bilinear map costs
$C\nu^{-4}$. Taking $g=-\ee^{-\gamma\nu t}u\cdot\grad u$ in
\eqref{forced} thus gives a contraction on the ball of radius
$2C\norm{u_{\rm in}}_{H^1}$ for sufficiently small $\epsilon$.
Undo the weight to obtain \eqref{ns} and \eqref{nonlin-decay}.
The solution is real by conjugation. For uniqueness among strong
solutions on each finite interval, test the difference equation
in $L^2$, moving the derivative in the surviving nonlinear term to
the difference. One solution belongs to $L^2_t L^\infty$ by the
same inequality, giving an integrable Gronwall coefficient for
each $\nu>0$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}